\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The entropy of a leaf is the charge of its dilation: an area law from the first moment of the mass, the sign of clumping, and a first law for stars at rest},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The entropy of a leaf is the charge of its dilation: an area law
from the first moment of the mass, the sign of clumping, and a first law
for stars at rest}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Take space to be one closed three-dimensional hypersurface, the leaf,
advancing along its normal through flat Euclidean four-space. Its
curvature integrals carry an entropy \(S\), given by the area law, an
energy \(E\) and a temperature \(T\). We ask what matter does to them.

On a leaf at rest, of any shape, \(S = 2\pi\int h\rho\,dV\), where
\(\rho\) is the energy density and \(h = X\cdot\nu\) the signed distance
from the origin to the tangent hyperplane. The integral is the charge of
the dilation, the matter's energy carried along the dilation's normal
speed \(h\), and on the round leaf the dilation is the advance; read
this way the law has Wald's form, with a change of scale in place of a
horizon's boost. Moving the leaf by \(\varphi\) along its normal costs
\(\delta S = 4\pi\int\varphi\rho\,dV\), and empty space costs nothing.

For a small dent, clumping matter changes the entropy by its
gravitational self-energy over the temperature, \(E_G/T\), times a
number that depends only on what is held fixed: \(-1\) at fixed energy,
\(+1\) at fixed volume, \(+2\) at fixed enclosed four-volume, and in
every case \(\Delta E = T\Delta S + E_G\), to leading order. At fixed
energy the result is exact at every size for a convex leaf, with
\(E_G = \tfrac12(E - 2TS)\). That settles an old puzzle about the sign.
The number \(E_G/T\) stays the same as the leaf advances, so a leaf
never forgets a dent.

For uniform stars of one mass at rest, compared at different radii,
\(dE = T\,dS\) exactly, with \(T\) the temperature of the star's own cap
of the leaf, and \(E\) rises by twice the binding energy. Dust in free
fall is different: its leaf's energy barely changes, and the entropy of
the leaf around it falls slightly, while the whole leaf's advance gains
far more. The entropy of the stars at rest is there once the matter is
brought to rest and its binding energy has left; how it arrives, through
shocks or radiation, is not computed here.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25716926}{10.5281/zenodo.25716926},
with its verification scripts (tests 662, 3001, 3018, 3019, 3020, 3033
and 3089, and \texttt{p8\_checks.py}) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

A closed hypersurface in flat four-space has four curvature integrals,
the coefficients of Steiner's polynomial for its parallel bodies. An
earlier paper {[}G1{]} showed that they carry a thermodynamics. One is
an entropy by the area law, one an energy, and moving the hypersurface
along its normal is a first law. Smarr's relation \(E = 2TS\) holds only
for the round sphere. All of that is geometry, with no matter named.

In this programme the hypersurface is space itself: one closed leaf,
advancing, with matter on it. Matter dents it. This paper puts the
matter in, and asks what the entropy is made of, whether clumping raises
or lowers it, and what happens when a star contracts or a cloud falls.

\textbf{What is known.} The integral formulas behind Theorem 1 are
Minkowski's (1903) for convex bodies and Hsiung's (1954) in general.
They have been used in relativity, for example by Gibbons (1997) for
collapsing shells and by Wang, Wang and Zhang (2017). Wald (1993) showed
that a horizon's entropy is a Noether charge. Bekenstein (1981) bounded
a body's entropy by \(2\pi\) times its energy times its radius. That
gravity's entropy should rise as matter clumps is Penrose's (1979) idea,
and Clifton, Ellis and Tavakol (2013) review ways to define one. For the
leaf, {[}G1{]} and {[}M3{]} have the exact deficits and the conserved
charges of the advance, {[}G2{]} has the energy of a leaf at rest as
twice its mass, and {[}W8{]} has the deficit in Smarr's relation as
twice the self-energy of a small dent.

\textbf{What is new.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The entropy as a first moment of the mass (Theorem 1),} for any
  closed leaf: the charge of the dilation, which on the round leaf is
  the advance.
\item
  \emph{Smarr's deficit at any size (Theorem 2):} an exact form of which
  {[}W8{]}'s is the leading term.
\item
  \emph{The sign of clumping (Theorem 3):} one quantity, \(E_G/T\), and
  three integers.
\item
  \emph{One first law for a leaf with dents (Corollary 1),} whatever is
  held fixed, and what the advance keeps of a dent (Section 6).
\item
  \emph{A first law for stars at rest (Theorem 4),} with the binding
  energy as the heat.
\item
  \emph{Free fall (Section 8),} where that first law does not apply, and
  why.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-setting}{%
\subsection{2. The setting}\label{the-setting}}

Units are \(c = \hbar = k_B = 1\); Newton's constant \(G\) is kept.

\begin{itemize}
\tightlist
\item
  \textbf{The leaf and its advance.} Space is one closed three-sphere
  \(\Sigma\) in flat \(E^4\), moving outward along its normal \(\nu\),
  and matter lies on it. The \emph{advance} is the direction it moves
  in, and its successive positions are its \emph{history}. There is no
  time in \(E^4\). Lorentzian physics is obtained by
  Osterwalder--Schrader reconstruction along the advance {[}W4{]}.
\item
  \textbf{The rungs.} \(K\) is the leaf's second fundamental form in
  \(E^4\), \(\sigma_k\) the elementary symmetric functions of its
  principal curvatures, and \(W_k = \int_\Sigma\sigma_k\,dV\). \(W_0\)
  is the volume and \(W_3 = 2\pi^2\) for every leaf here. A normal
  displacement \(\varphi\) gives
  \(\delta W_k = (k+1)\int\varphi\,\sigma_{k+1}\,dV\) (Reilly 1973).
\item
  \textbf{The thermodynamics} {[}G1{]}. \(S = W_1/4G\) is the area law,
  and
  \[E = \frac{W_2}{4\pi G}, \qquad T = \frac{3W_3}{2\pi W_2}. \tag{1}\]
  On a round leaf of radius \(a\), \(T = 1/2\pi a\) and \(E = 2TS\). On
  a convex leaf \(T = 1/2\pi\bar h\). Here \(h = X\cdot\nu\) is the
  signed support function: the distance from the origin to the tangent
  hyperplane at the point \(X\), taken negative where the outward normal
  faces the origin. It is positive everywhere on a convex leaf with the
  origin inside, and in general it is not the unsigned distance.
  \(\bar h\) is its mean over the directions of the normal.
\item
  \textbf{Matter.} Gauss's equation in flat \(E^4\) is
  \(R = 2\sigma_2\), with \(R\) the leaf's scalar curvature. Write
  \[\mu = \frac R{16\pi G} = \frac{\sigma_2}{8\pi G}. \tag{2}\] On a
  \emph{leaf at rest}, one whose shape and size are momentarily not
  changing, the constraint equation of general relativity says that
  \(\mu = \rho\), the energy density, with every form of energy counted.
  On a changing leaf \(\mu\) differs from \(\rho\) by a term from the
  motion. For a Friedmann leaf, \(\mu = \rho - 3H^2/8\pi G\), with \(H\)
  the Hubble rate.
\item
  \textbf{Dents.} To first order a density contrast \(\delta\rho\) on a
  round leaf raises it by \(a\zeta\) along the normal, with {[}S5{]}
  \[(-\Delta - 3)\,\zeta = 4\pi Ga^2\,\delta\rho, \qquad \zeta \to \frac{Gm}r\ \text{near a mass } m, \tag{3}\]
  \(\Delta\) being the Laplacian of the unit sphere. So \(\zeta\) is
  minus Newton's potential, and the self-energy of the matter, taken
  positive, is \(E_G = \tfrac12\int\zeta\,\delta\rho\,dV\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-entropy-is-the-charge-of-the-dilation}{%
\subsection{3. The entropy is the charge of the
dilation}\label{the-entropy-is-the-charge-of-the-dilation}}

\textbf{Theorem 1.} \emph{For any smooth closed leaf in \(E^4\), convex
or not, and any origin:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\displaystyle S = 2\pi\int_\Sigma h\,\mu\,dV\), \emph{with
  \(h = X\cdot\nu\) the signed support function, and}
  \(\displaystyle E = 2\int_\Sigma\mu\,dV\);
\item
  \emph{a displacement \(\varphi\) along the normal changes the entropy
  by} \(\displaystyle\delta S = 4\pi\int_\Sigma\varphi\,\mu\,dV\).
\end{enumerate}

\emph{On a leaf at rest \(\mu\) is the energy density \(\rho\).}

\emph{Proof.} Let \(X^T\) be the part of the position vector tangent to
the leaf, and \(T_1 = \sigma_1g - K\), with \(g\) the leaf's metric. In
a flat space \(T_1\) is divergence-free, by Codazzi's equation, and
\(\nabla_aX^T_b = g_{ab} - hK_{ab}\). So
\(\mathrm{div}(T_1X^T) = 2\sigma_1 - 2h\sigma_2\), and integrating over
the closed leaf, \(W_1 = \int h\,\sigma_2\,dV\). With (2) this is the
first formula, and \(E\) is (1) with (2). Part 2 is
\(\delta W_1 = 2\int\varphi\,\sigma_2\,dV\). The origin does not matter,
because \(\int\nu\,\sigma_2\,dV = 0\): translations change nothing
{[}M3{]}. \(\square\) \emph{(\texttt{p8\_checks} P1, P2, C1)}

The area law is usually an integral over curvature with no matter in
sight. Here it is a sum over the matter, \(2\pi h\) for each unit of
energy. Vacuum adds nothing, however strongly the leaf is bent there.

\textbf{Why \(2\pi\), and why \(h\).} The dilation of \(E^4\) is the
vector field \(\xi = X\). Let \(\sigma = \ln r\) measure it. A step
\(d\sigma\) moves every point \(X\) of a leaf to \(X(1 + d\sigma)\),
which is a displacement \(h\,d\sigma\) along the normal: \(h\) is the
dilation's normal speed. For matter at rest, whose energy current is
\(\rho\) along the normal and nothing along the leaf,
\[D = \int_\Sigma T(\xi, \nu)\,dV = \int_\Sigma h\,\rho\,dV \tag{4}\] is
the dilation's charge, the matter's energy carried along \(\xi\) through
the leaf. On a round leaf the advance is the dilation, a change of
scale, so there \(D\) is the energy conjugate to the advance measured in
\(\sigma\). On a leaf with dents the two differ: the dilation moves each
point at speed \(h\), the parallel advance of Section 6 every point at
one speed, and \(D\) is the charge of the dilation. The temperature in
the same unit is \(aT = 1/2\pi\), the same on every leaf. So
\(S = D/T_\sigma\) with \(T_\sigma = 1/2\pi\), which is the form of
Wald's formula. A stationary horizon's entropy is \(2\pi\) times the
charge of the boost that fixes it, in units where the surface gravity is
one. For Schwarzschild the charge is \(\kappa A/8\pi G = TS = M/2\)
\emph{(test 3020 P10)}. Both \(2\pi\)'s are the same full turn in the
plane of the advance {[}G1{]}. A horizon uses the boost, the quarter
turn of a rotation in that plane. The closed leaf, which has no horizon
and no global boosts, uses the dilation.

\textbf{Bekenstein's form.} With \(M_p = \int\rho\,dV\) the total proper
mass, Theorem 1 reads \(S = 2\pi M_p\langle h\rangle\), where
\(\langle h\rangle\) is the mean of \(h\) weighted by the mass. This is
the form of Bekenstein's bound, with an equality in place of the
inequality and the mean support distance in place of a radius. It is the
leaf's entropy, and not a bound on the entropy of the matter.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{smarrs-deficit}{%
\subsection{4. Smarr's deficit}\label{smarrs-deficit}}

\textbf{Theorem 2.} \emph{Let the leaf be at rest and strictly convex,
\(\zeta = h/\bar h - 1\), and \(M_p = \int\rho\,dV\). Then, whatever the
size of the dents,}
\[M_p - TS = -\int_\Sigma\zeta\,\rho\,dV \ge 0, \qquad E - 2TS = 2(M_p - TS), \tag{5}\]
\emph{with equality only for the round leaf. For small dents
\(E - 2TS = \int\zeta\,\delta\rho\,dV = 2E_G\) to leading order}
{[}W8{]}.

\emph{Proof.} \(T = 1/2\pi\bar h\), so
\(TS = \int(h/\bar h)\,\rho\,dV = M_p + \int\zeta\rho\,dV\), and
\(E = 2M_p\). The sign is the Alexandrov--Fenchel inequality
\(W_2^2 \ge 3W_1W_3\), since \(E - 2TS = (W_2^2 - 3W_1W_3)/4\pi GW_2\)
{[}G1{]}. That deficit is
\(6\pi^2\bar h^2\int\zeta(-\Delta - 3)\zeta\,d\nu\) over the directions
of the normal {[}M3{]}, and equation (3) makes it
\(4\pi GW_2\int\zeta\,\delta\rho\,dV\) to leading order. \(\square\)
\emph{(\texttt{p8\_checks} P3, C2; test 3018 P2; test 3089 P1)}

The two forms have opposite signs because \(\zeta\) averages to zero
over the directions of the normal and not over the leaf. Where \(\zeta\)
is positive the leaf bends more, so those directions take up less than
their share of its volume, and in (5) that outweighs the extra density
there.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{does-clumping-raise-the-entropy}{%
\subsection{5. Does clumping raise the
entropy?}\label{does-clumping-raise-the-entropy}}

Two statements seem to disagree. At fixed energy the round leaf has the
most entropy, \(S \le \tfrac23GE^2\) {[}G1{]}, so clumping lowers it.
Yet gravity's entropy is expected to rise as matter clumps (Penrose
1979). Both are true, and the difference is what is held fixed.

\textbf{Theorem 3.} \emph{Deform a round leaf by a small dent of
self-energy \(E_G\), not a mere translation. To leading order}
\[\Delta S = \frac{E_G}T\times\begin{cases}-1 & \text{at fixed energy } E,\\ +1 & \text{at fixed volume } W_0,\\ +2 & \text{at fixed enclosed four-volume } V_4,\end{cases} \tag{6}\]
\emph{whatever the shape of the dent. The first is exact at every size
for a convex leaf, with \(E_G\) standing for \(\tfrac12(E - 2TS)\).}

\emph{Proof.} Put \(u = \bar h\) and \(36\pi^4q = W_2^2 - 3W_1W_3\).
Steiner's polynomials in terms of \(u\) are {[}M3{]}
\[W_2 = 6\pi^2u, \qquad W_1 = 6\pi^2(u^2 - q), \qquad W_0 = 2\pi^2(u^3 - 3qu) + \dots, \qquad V_4 = \tfrac{\pi^2}2(u^4 - 6qu^2) + \dots,\]
where the dots are of third order or higher in the dent, and \(q\) is of
second. Fixed \(W_2\) means fixed \(u\), so \(W_1\) changes by
\(-6\pi^2q\) exactly. Fixed \(W_0\) needs \(\delta u = q/u\), and
\(u^2 - q\) then changes by \(+q\). Fixed \(V_4\) needs
\(\delta u = 3q/2u\), and it changes by \(+2q\). Last, \(S = W_1/4G\)
and \(2E_G = 36\pi^4q/4\pi GW_2\) give
\(6\pi^2q/4G = 2\pi uE_G = E_G/T\). \(\square\)
\emph{(\texttt{p8\_checks} P4; test 662 P2; test 3033 P11, C4; test 3089
P3)}

So one energy and one temperature set the size, and the shape drops out.
At fixed energy the mean radius cannot change, and bending the leaf out
of round costs entropy. At fixed volume the mean radius has to grow to
make room for the dent, and the growth wins.

\textbf{Corollary 1 (the first law of a leaf with dents).}
\emph{Whatever is held fixed, to leading order}
\[\Delta E = T\,\Delta S + E_G. \tag{7}\]

\emph{Proof.} In the notation above \(E = 3\pi u/2G\) and
\(S = 3\pi^2(u^2 - q)/2G\). So \(\Delta E = 3\pi\,\delta u/2G\),
\(T\Delta S = \Delta E - 3\pi q/4Gu\), and the last term is \(E_G\).
\(\square\) \emph{(\texttt{p8\_checks} P8)}

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
held fixed & \(\Delta E\) & \(T\,\Delta S\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
energy & \(0\) & \(-E_G\) \\
entropy & \(+E_G\) & \(0\) \\
volume & \(+2E_G\) & \(+E_G\) \\
enclosed four-volume & \(+3E_G\) & \(+2E_G\) \\
\end{longtable}

So the puzzle about the sign was a puzzle about one law. Heat and work
share the change of energy, and the work is always the self-energy of
the dent. The energy of the leaf is also the price of one bit shared by
all its points {[}G2{]}. A dent makes agreement dearer, unless the leaf
shrinks to pay for it.

On the real leaf none of the four is fixed, and the next three sections
follow what does happen.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-the-advance-keeps}{%
\subsection{6. What the advance keeps}\label{what-the-advance-keeps}}

Let a leaf with dents advance by equal steps along its normal. Then
\(\bar h\) grows by the step, and \(q\) does not change {[}M3{]}. In
terms of the thermodynamics that is a conserved charge {[}G1{]},
\[\mathcal C = E^2 - \frac{3S}{2G} = \frac{9\pi^2}{4G^2}\,q \ge 0 .\] It
is zero for a round leaf and for no other.

\textbf{Proposition 5 (a dent is not forgotten).} \emph{Along the
advance the self-energy \(E_G\) and the temperature \(T\) both fall as
\(1/\bar h\), and}
\[\frac{E_G}T = \frac{3\pi^2q}{2G} = \frac{2G}3\,\mathcal C\] \emph{is
constant, with \(E_G = \frac12(E - 2TS)\) at any size of the dents.}

\emph{Proof.} \(E_G = 36\pi^4q/8\pi GW_2 = 3\pi q/4G\bar h\) and
\(T = 1/2\pi\bar h\). \(\square\) \emph{(\texttt{p8\_checks} P8; test
3020 P1, P2)}

So the price of a dent in entropy, the quantity that Theorem 3 counts
in, is fixed when the dent is made. The leaf's whole entropy grows as
\(\bar h^2\). The leaf therefore looks rounder and rounder while nothing
on it has been smoothed. Only matter that moves can change the price.
That is the subject of the next two sections. The history also remembers
how it was. Followed inward, a leaf with dents runs out of entropy at
\(\bar h = \sqrt q\), before it runs out of size, where a round one
shrinks to a point.

\textbf{The other laws.} The advance is one motion of the leaf. A
translation is another, and it changes none of the four rungs. For each
rung and each of the four directions that gives a law,
\(\int\nu\,\sigma_{k+1}\,dV = 0\), sixteen in all ({[}M3{]}, {[}G1{]}).
The one used in Theorem 1 says that the matter on a leaf at rest is
balanced about its centre, \(\int\nu\,\rho\,dV = 0\): a closed universe
has no net pull. And a rung depends on the leaf's own metric and not on
how its points are named. By Noether's second theorem its gradient with
respect to the metric has then no divergence, as Einstein's tensor has
none. For the energy rung the gradient is Einstein's tensor. For the
entropy it is of fourth order in the metric, and the term that makes it
work is the one that measures how far the metric is from fitting into
\(E^4\) ({[}G1{]}, Proposition 4.5; tests 3001, 3020).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-first-law-for-stars-at-rest}{%
\subsection{7. A first law for stars at
rest}\label{a-first-law-for-stars-at-rest}}

Put a uniform star of gravitational mass \(M\) and radius \(R_s\) on a
closed leaf, held at rest, in the hollow left by gathering its matter
from the cosmic dust (Einstein and Straus 1945). The leaf then has three
smooth pieces {[}R2{]}:

\begin{itemize}
\tightlist
\item
  the round leaf of radius \(a\), outside the hollow of areal radius
  \(R_0 = (2GMa^2)^{1/3}\);
\item
  Flamm's paraboloid for the mass \(M\), from \(R_0\) down to \(R_s\),
  where space is empty;
\item
  a cap of a round three-sphere of radius
  \(a_{\rm in} = (R_s^3/2GM)^{1/2}\), which is the star.
\end{itemize}

They join without a kink. At \(R_s = R_0\) the leaf is the undented
round one. The star's pressure does not enter, since on a leaf at rest
only the energy density bends space. Such stars exist down to
\(R_s = \tfrac94GM\) (Buchdahl 1959), and below that, to \(2GM\), the
leaf is that of dust at the moment it is released.

\textbf{Theorem 4.} \emph{Compare leaves with the same \(M\) and \(a\)
and smaller and smaller \(R_s\), down to \(2GM\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(W_3\) stays \(2\pi^2\), and \(W_0\), \(W_1\) and \(W_2\) all
  rise, in the ratio
  \(dW_0 : dW_1 : dW_2 = a_{\rm in}^2 : 2a_{\rm in} : 1\).}
\item
  \emph{So \(dE = T_{\rm in}\,dS\) exactly, with
  \(T_{\rm in} = 1/2\pi a_{\rm in}\) the temperature of the star's own
  cap.}
\item
  \emph{\(E\) rises by twice the binding energy. If \(B = M_* - M\),
  with \(M_* = \int\rho\,dV\) over the star, then \(dE = 2\,dB\).}
\item
  \emph{Smarr's deficit rises:
  \(d(W_2^2 - 3W_1W_3) = 12\pi^2(\bar h - a_{\rm in})\,dW_2 > 0\), with
  \(\bar h = W_2/6\pi^2\).}
\end{enumerate}

\emph{Proof.} Two such leaves agree outside the star and along the
paraboloid, so the displacement \(\varphi\) vanishes there. It is
non-zero only on the cap, and there it is outward: the smaller star sits
deeper. On the cap \(\sigma_1, \sigma_2, \sigma_3\) are
\(3/a_{\rm in}\), \(3/a_{\rm in}^2\), \(1/a_{\rm in}^3\), constants.
With \(\Phi = \int\varphi\,dV\), the changes are
\(\delta W_0 = 3\Phi/a_{\rm in}\), \(\delta W_1 = 6\Phi/a_{\rm in}^2\)
and \(\delta W_2 = 3\Phi/a_{\rm in}^3\), which is part 1. For part 2,
\[\frac{dE}{dS} = \frac{dW_2/4\pi G}{dW_1/4G} = \frac1{2\pi a_{\rm in}}.\]
Part 3 is \(E = 2\int\rho\,dV\) with \(M\) and the cosmic dust
unchanged. Part 4 follows from part 1, and \(\bar h > a_{\rm in}\)
because \(\bar h\) starts at \(a\) and rises while \(a_{\rm in}\) starts
at \(a\) and falls. \(\square\) \emph{(\texttt{p8\_checks} P5, P6, C3;
test 3033 P12; test 3089 P5)}

Written out, with \(x = (2GM/R_s)^{1/2}\),
\[\frac{dW_2}{dx} = \frac{12\pi GM}x\left[\frac2{\sqrt{1 - x^2}} - \frac{3(\arcsin x - x\sqrt{1 - x^2})}{x^3}\right], \tag{8}\]
and the bracket is positive for \(0 < x < 1\).

\textbf{What it says.} The heat in this first law is gravitational
binding energy, \(T_{\rm in}\,dS = 2\,dB\). In Newton's limit
\(B = \tfrac35GM^2/R_s\). A star that contracts at fixed \(M\) raises
the leaf's entropy because it is bound more tightly. Each unit of
binding energy is worth \(4\pi a_{\rm in}\) of entropy, so most of the
gain comes early, while the star is large and its cap is cold.

\textbf{How much.} From the smooth leaf to \(R_s = 2GM\), the entropy
gained, for a leaf much larger than the hole, is
\[\Delta S \simeq \frac65\left(\frac a{2GM}\right)^{1/3}\times4\pi GM^2. \tag{9}\]
The last factor is the entropy of the black hole that the star is about
to become. So bringing the matter together from the cosmic dust is worth
far more, on the leaf, than the horizon at the end of it.
\emph{(\texttt{p8\_checks} P6)}

\textbf{A star of any structure.} From Theorem 1 and Reilly's formula, a
change of a static star's leaf by \(\varphi\) gives
\(dS = 4\pi\int\varphi\rho\,dV\) and
\(dE = (3/4\pi G)\int\varphi\,\sigma_3\,dV\). Each element of matter
then has its own temperature, \(1/2\pi\) over the mean of the leaf's
three radii of curvature there.

\textbf{Two masses.} The leaf's energy \(E\) is twice the proper mass of
everything on it. The mass that attracts is Komar's, which inside a
static star is \(Q = F\,(m + 4\pi r^3p)\), with \(m(r)\) the mass within
\(r\), \(p\) the pressure and \(F\) the factor by which matter focuses
radial light {[}R2{]}. For the uniform star \(Q = m\) at every radius.
\emph{(test 3020 P9)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{free-fall}{%
\subsection{8. Free fall}\label{free-fall}}

Theorem 4 compares stars at rest. A cloud of dust released from rest at
\(R_i\) and falling freely does not pass through those leaves. The leaf
is the matter's own proper-time level set. For the cloud that is a cap
whose half-angle \(\theta_s\) never changes,
\(\sin^2\theta_s = 2GM/R_i\), while its radius shrinks. We continue it
outside by test dust released from rest at the same moment, as the
definition of the leaf in {[}W4{]} has it for whatever matter is there.

\textbf{Proposition 6.} \emph{Label each shell by the radius \(R_*\) at
which it was released, or by \(\theta\) with \(\sin^2\theta = 2GM/R_*\).
When a shell has fallen to \(R(\tau,\theta)\), and the cloud's surface
to \(R_s(\tau)\), the leaf has \(W_3 = 2\pi^2\) and}
\[\Delta W_1 = c_1\,\Delta(R_s^2) + 4\pi\int_0^{\theta_s}\Delta(R^2)\tan^2\theta\,d\theta, \qquad
\Delta W_2 = c_2\,\Delta R_s + 4\pi\int_0^{\theta_s}\Delta R\,\frac{\sin^3\theta}{\cos^2\theta}\,d\theta, \tag{10}\]
\emph{where \(\Delta\) is the change since release,
\(c_1 = 6\pi(\theta_s - \sin\theta_s\cos\theta_s)/\sin^2\theta_s - 4\pi\tan\theta_s\)
and
\(c_2 = 6\pi(\theta_s - \sin\theta_s\cos\theta_s)/\sin\theta_s - 4\pi\sin^2\theta_s/\cos\theta_s\).}

\emph{Proof.} Outside the cloud the leaf's profile makes the angle
\(\theta\) with the hyperplanes orthogonal to its axis, and \(\theta\)
belongs to the shell. So
\(W_1 = 4\pi\int(2\sin\theta\,R\,d\ell + R^2d\theta)\) and
\(W_2 = 4\pi\int(\sin^2\theta\,d\ell + 2R\sin\theta\,d\theta)\), with
\(d\ell = dR/\cos\theta\) along the profile. Integrate by parts, and add
the cap. \(\square\) \emph{(\texttt{p8\_checks} P7)}

With each shell on its cycloid, from release to \(R_s = 2GM\):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
released at
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Delta S\) in free fall
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Delta E\) in free fall
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Delta S\) between stars at rest
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Delta E\) between stars at rest
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(10\,GM\) & \(-0.77\) & \(+0.038\) & \(+55.6\) & \(+2.58\) \\
\(100\,GM\) & \(-2.8\) & \(+0.0042\) & \(+134\) & \(+2.70\) \\
\(1000\,GM\) & \(-8.7\) & \(+0.0004\) & \(+366\) & \(+2.71\) \\
\end{longtable}

\emph{Entropies are in units of \(GM^2\) and energies in units of
\(M\).}

In free fall the energy hardly moves. The dust's binding energy has
become energy of motion, and \(\mu\) in Theorem 1 counts the one against
the other. No heat is released, and the entropy does not rise; it falls
slightly. The entropy of Theorem 4 belongs to the matter once it is at
rest, brought there by pressure, by shocks or by radiating, with its
binding energy gone. That is the ordinary rule for gas, found here in
the shape of the leaf; how the entropy arrives on the way is the
calculation Section 9 leaves open. The small fall is local, the leaf
around the cloud compared with itself at release. In the same time
\(\tau\) the whole leaf advances, and its entropy grows by about
\(3\pi^2a^2H\tau/G\), vastly more.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-rests-on-what}{%
\subsection{9. What rests on what}\label{what-rests-on-what}}

Theorems 1 and 2, the exact part of Theorem 3, and Theorem 4 are
identities of a leaf in \(E^4\). The physics is in the names: the area
law with \(1/4G\) on the leaf, derived from its corrugations in
{[}W1{]}; the energy and temperature of {[}G1{]}; and the leaf itself
{[}W4{]}. If any of those fails, so do the readings here.

Two calculations would push this further. A cloud that falls and then
shocks should show the leaf's entropy rise at the shock and not before.
And Theorem 4's first law, with \(M\) also falling as the star radiates,
should connect the leaf's entropy to that of the light given off.
Neither has been done.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification}{%
\subsection{Appendix V. Verification}\label{appendix-v.-verification}}

Every script runs alone under \texttt{python3\ -I};
\texttt{RUN\_LOG.txt} is the output of the final run.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
checks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 1 & \texttt{p8\_checks} P1, P2, C1 \\
Wald's charge at a horizon & test 3020 P10 \\
Theorem 2 & \texttt{p8\_checks} P3, C2; test 3018 P2; test 3089 P1 \\
Theorem 3 & \texttt{p8\_checks} P4; test 662 P2; test 3033 P11, C4; test
3089 P3, C1 \\
Theorem 4, equation (8) & \texttt{p8\_checks} P5, C3; test 3033 P12;
test 3089 P5, C3 \\
binding energy, equation (9) & \texttt{p8\_checks} P6 \\
Komar's mass inside a star & test 3020 P9, C4 \\
Corollary 1, Proposition 5 & \texttt{p8\_checks} P8; test 3020 P1, P2,
C1 \\
the sixteen laws; Noether's second theorem & test 3020 P1, P3 to P5;
test 3001 \\
Proposition 6 and the table & \texttt{p8\_checks} P7 \\
\end{longtable}

\textbf{Use of AI systems.} The programme is the author's. Google's
Gemini wrote the first draft of this paper and tests 3001, 3018, 3019,
3020, 3033 and 3089. Anthropic's Claude wrote test 662 and
\texttt{p8\_checks.py}. Claude checked the draft against its sources and
scripts and against the deposited papers, removed what those already
contain, added Theorem 1, the exact part of Theorem 2, the common form
in Theorem 3, Corollary 1, Proposition 5, the proof of Theorem 4 and
Section 8, and rewrote the text. Every claim is checked by a script here
or in a cited bundle, or is a cited result. All errors remain the
author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  J. D. Bekenstein, \emph{Universal upper bound on the entropy-to-energy
  ratio for bounded systems}, Phys. Rev.~D 23 (1981) 287--298.
\item
  H. A. Buchdahl, \emph{General relativistic fluid spheres}, Phys.
  Rev.~116 (1959) 1027--1034.
\item
  T. Clifton, G. F. R. Ellis and R. Tavakol, \emph{A gravitational
  entropy proposal}, Class. Quantum Grav. 30 (2013) 125009.
\item
  A. Einstein and E. G. Straus, \emph{The influence of the expansion of
  space on the gravitation fields surrounding the individual stars},
  Rev.~Mod. Phys. 17 (1945) 120--124.
\item
  G. W. Gibbons, \emph{Collapsing shells and the isoperimetric
  inequality for black holes}, Class. Quantum Grav. 14 (1997)
  2905--2915.
\item
  C.-C. Hsiung, \emph{Some integral formulas for closed hypersurfaces},
  Math. Scand. 2 (1954) 286--294.
\item
  H. Minkowski, \emph{Volumen und Oberfläche}, Math. Ann. 57 (1903)
  447--495.
\item
  R. Penrose, \emph{Singularities and time-asymmetry}, in \emph{General
  Relativity: An Einstein Centenary Survey}, eds.~S. W. Hawking and W.
  Israel (Cambridge University Press, 1979) 581--638.
\item
  R. C. Reilly, \emph{Variational properties of functions of the mean
  curvatures for hypersurfaces in space forms}, J. Differential Geom. 8
  (1973) 465--477.
\item
  R. M. Wald, \emph{Black hole entropy is the Noether charge}, Phys.
  Rev.~D 48 (1993) R3427--R3431.
\item
  M.-T. Wang, Y.-K. Wang and X. Zhang, \emph{Minkowski formulae and
  Alexandrov theorems in spacetime}, J. Differential Geom. 105 (2017)
  249--290.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}G2{]} \emph{The price of a shared bit is the energy of a
  hypersurface: Euclidean tensor prices and the Steiner ladder in four
  dimensions}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589}.
\item
  {[}M3{]} \emph{The quermassintegral ladder of convex hypersurfaces in
  Euclidean four-space: exact Alexandrov--Fenchel deficits, the
  depressed Steiner cubic, and Noether conservation laws}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017112}{10.5281/zenodo.25017112}.
\item
  {[}R2{]} \emph{Clocks inside a star: the tilt of the Flamm embedding
  times the focusing of radial light}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322811}{10.5281/zenodo.24322811}.
\item
  {[}S5{]} \emph{Nodes, density and potential on a closed three-sphere:
  the Poisson equation of a closed universe as a collective field}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322827}{10.5281/zenodo.24322827}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W8{]} \emph{Collapse without spontaneous radiation: the conditional
  wavefunction on one leaf, the Diósi--Penrose energy as two lifts, and
  the quantum Jeans scale on a closed universe}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25023874}{10.5281/zenodo.25023874}.
\end{itemize}

\end{document}